\documentclass[11pt]{article}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\begin{document}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\title{\vspace{-1.1cm}Hurwitz Generation of Finite Classical Simple Groups: A Table of Criteria}
\author{Li Haoye}
\date{}
\begin{center}
{\LARGE\bfseries Hurwitz Generation of Finite Classical Simple Groups\par}
\vspace{3pt}{\Large A Table of Criteria\par}
\vspace{6pt}{\large Li Haoye\par}
\end{center}
\begingroup\small\noindent\textbf{Abstract.}
We announce, without proofs, arithmetic criteria that determine exactly which finite classical simple groups are Hurwitz groups. The sharp uniform thresholds in natural dimension are 32 for linear groups, 39 for unitary groups, 26 for symplectic groups, 25 for odd-dimensional orthogonal groups over odd fields, and 26 for both families of even-dimensional orthogonal groups. We also announce corrections to published non-generation results for unitary groups of dimensions 19 and 23 in characteristic two. Full proofs will appear separately in a series of companion papers.
\par\endgroup
\textbf{Classification.} A finite group $G$ is Hurwitz if $G=\langle x,y\rangle$ with
$|x|=2$, $|y|=3$ and $|xy|=7$. For the nonabelian simple groups considered here, the affirmative conditions below are necessary and sufficient. They concern the simple quotient. An involution in the quotient may, for example, lift to an element of order four.

\section*{Corollary: Sharp uniform dimension bounds}
In each row, $N$ is the least admissible natural dimension such that every admissible $n\ge N$ gives a Hurwitz group over every field in the stated range. The last column gives a non-Hurwitz group in the immediately preceding admissible dimension.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{llcl}
\toprule
Family & Range & $N$ & Counterexample\\\midrule
$\mathrm{PSL}_n(q)$ & all $q$ & 32 & $\mathrm{PSL}_{31}(3)$\\
$\mathrm{PSU}_n(q)$ & all $q$ & 39 & $\mathrm{PSU}_{38}(4)$\\
$\mathrm{PSp}_n(q)$ & $n$ even & 26 & $\mathrm{PSp}_{24}(2)$\\
$\mathrm P\Omega_n(q)$ & $n,q$ odd & 25 & $\mathrm P\Omega_{23}(3)$\\
$\mathrm P\Omega_n^+(q)$ & $n$ even & 26 & $\mathrm P\Omega_{24}^+(2)$\\
$\mathrm P\Omega_n^-(q)$ & $n$ even & 26 & $\mathrm P\Omega_{24}^-(2)$\\
\bottomrule
\end{tabular}
\end{center}
For even $q$, the odd-dimensional orthogonal group is the symplectic group in dimension $n-1$. Including these fields changes the odd-dimensional threshold to 27, since dimension 25 at $q=2$ gives $\mathrm{PSp}_{24}(2)$.

\textbf{Notation.} Write $q=p^f$ with $p$ prime and $f\ge1$. In $\mathrm{PSU}_n(q)$ the fixed field has order $q$ and the matrix field has order $q^2$. Alternatives are inclusive. Put
\[
 r=q\bmod 7,\quad S:\ r\in\{1,6\},\quad a=q\bmod21,\quad d_j:\ j\mid(q+1).
\]
\subsection*{Linear and unitary groups through dimension seven}
For $\mathrm{PSL}_2(q)$ require $f=1$ if $p\bmod7\in\{0,1,6\}$ and $f=3$ otherwise~\cite{M}. In dimensions three and four only $\mathrm{PSL}_3(2)$ qualifies~\cite[Thm.~1.3]{PT}.

For dimensions five to seven we use~\cite[Thm.~1.3(ii)--(iv)]{PT}. With $o_b(t)$ the order of $t$ modulo $b$, set
\[
 m_5=o_5(p)o_7(p^2),\qquad m_6=o_9(p),\qquad m_7=o_{49}(p).
\]
For $\mathrm{PSL}_n(q)$ require $m_n$ odd and $f=m_n$. For $\mathrm{PSU}_n(q)$ require $m_n$ even and $2f=m_n$. When an order is undefined, the only positive case is $\mathrm{PSU}_5(49)$, written $\mathrm{PSU}_5(7^4)$ in the matrix-field convention of~\cite{PT}.
\newpage
\section*{Linear groups $\mathrm{PSL}_n(q)$ from dimension eight}
\begin{center}
\begin{tabular}{cl}
\toprule
$n$ & Affirmative condition\\\midrule
8 & $4\mid(q-1)$\\
9 & $3\mid(q-1)$ and test I below\\
10 & $5\mid(q-1)$ and $r\notin\{3,5\}$\\
11 & $11\mid(q-1)$ and $r\notin\{3,5\}$\\
12 & Test II below\\
13 & $13\mid(q-1)$\\
14 & $3\mid(q-1)$ or $49\mid(q-1)$\\
15--31 & All except as specified below\\
$\ge32$ & All\\\bottomrule
\end{tabular}
\end{center}
\textbf{I.} Accept $r\in\{0,1,6\}$. For $r\in\{2,4\}$ accept precisely if $f=1$ or if $f=2$ and $(p\bmod3,p\bmod7)\in\{(1,3),(1,5),(2,2),(2,4)\}$. Reject all other cases.

\textbf{II.} For $p=2$ require $3\mid f$. For odd $p$ use the first applicable rule.
\begin{enumerate}
\item If $r=1$, accept.
\item If $r\in\{0,6\}$ or $f=1$, require $q\equiv1$ modulo 8 or modulo 9.
\item Otherwise require $f=2$ and the following test. For $p\bmod7\in\{2,4\}$ require $p\bmod8\in\{3,5,7\}$ or $p\bmod9=8$. In all other cases require $p\bmod8\in\{1,3,5\}$ or $p\bmod9=1$.
\end{enumerate}
\textbf{Dimensions 15--31.} Set $z=\gcd(n,q-1)$. Match both $n$ and $z$. In the first table the listed residues give negative answers. A dash excludes no cases. For $p=7$, \emph{all} excludes every exponent with that $n,z$.
\begin{center}\small
\begin{tabular}{cc|cccc}
\toprule
$n$ & $z$ & $p=2$ & $p=3$ & $p=7$ & $p\notin\{2,3,7\}$\\
& & $f\bmod6$ & $f\bmod6$ & & $q\bmod21$\\\midrule
15 & 1 & 1, 5 & 1, 2, 3, 4, 5 & --- & 2, 5, 11, 17, 20\\
15 & 3 & 2, 4 & --- & --- & ---\\
16 & 2 & --- & 1, 3, 5 & --- & 2, 5, 11, 17, 20\\
16 & 1 & 1, 2, 4, 5 & --- & --- & ---\\
17 & 1 & 1, 2, 4, 5 & 1, 3, 5 & all & 5, 10, 13, 17, 19, 20\\
18 & 2 & --- & 1, 3, 5 & --- & 5, 17\\
19 & 1 & 1, 2, 4, 5 & 1, 2, 3, 4, 5 & --- & 2, 5, 11, 17, 20\\
20 & 1 & 1, 5 & --- & --- & ---\\
22 & 1 & 1, 5 & --- & --- & ---\\
23 & 1 & 1, 2, 4, 5 & 1, 2, 4, 5 & --- & 2, 4, 5, 10, 11, 16, 17, 19\\
24 & 2 & --- & 1, 5 & --- & 5, 17\\
25 & 1 & --- & 1, 2, 4, 5 & --- & 5, 17\\
31 & 1 & --- & 1, 5 & --- & 5, 17\\
\bottomrule
\end{tabular}
\end{center}
In the following cases use the condition in the last column. All cases in dimensions 15--31 outside the two tables are affirmative.
\begin{center}\small
\begin{tabular}{ccll}
\toprule $n$ & $z$ & Field condition & Accept exactly when\\\midrule
15 & 3 & $a\in\{4,10,13,16,19\}$ & $f=1$ or $q\bmod9=1$\\
15 & 3 & $p=7$ & $f=1$ or $3\mid f$\\
16 & 2 & $a\in\{4,10,16,19\}$ & $f=1$\\
17 & 17 & $a\in\{5,10,17,19\}$ & $f=1$\\
18 & 2 & $a=20$ & $f=1,\ p\bmod84=41$ or $f=3,\ p\bmod84\in\{5,17\}$\\
\bottomrule\end{tabular}\end{center}
Here $a=q\bmod21$ is used only for $p\notin\{2,3,7\}$ in the conditional table.
\newpage
\section*{Unitary groups $\mathrm{PSU}_n(q)$ from dimension eight}
All unlisted dimensions are affirmative. In the even column $[b]_m$ means $f\equiv b\pmod m$. Alternatives are inclusive. Recall $d_j$ means $j\mid(q+1)$, $a=q\bmod21$, $r=q\bmod7$, and $S$ means $r\in\{1,6\}$.
\begin{center}\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{cll}
\toprule $n$ & Even $q$ & Odd $q$\\\midrule
8 & none & $d_4$\\
9 & $[3]_6$ & $d_3$ and ($S$ or ($f=1$ and $r\in\{3,5\}$))\\
10 & $[6]_{12}$ & $d_5$ and $r\notin\{2,4\}$\\
11 & $[15]_{30}$ & $d_{11}$ and $r\notin\{2,4\}$\\
12 & $[3]_6$ & See below\\
13 & $[6]_{12}$ & $d_{13}$\\
14 & $f$ odd & $d_3$ or $d_{49}$\\
15 & $f=1$ or $[3]_6$ or $[2]_4$ & $r=6$ or ($f=1$ and $d_3$) or $d_5$ or $d_9$\\
16 & none & $r=6$ or $q\bmod42=29$ or $d_4$ or ($f=1$ and $d_3$)\\
17 & $f=4$ or $[12]_{24}$ & See below\\
18 & $f$ odd & See below\\
19 & $[3]_6$ & $d_3$ or $d_7$ or $d_{19}$\\
20 & $4\nmid f$ & all\\
22 & $f$ odd & all\\
23 & $[3]_6$ & $d_{23}$ or $r\in\{0,1,6\}$\\
24 & $3\mid f$ & $d_4$ or $a\notin\{4,9,16,18\}$\\
25 & $3\mid f$ or $[2]_4$ & $d_5$ or $a\notin\{3,4,9,12,16,18\}$\\
26, 32, 38 & $f$ odd or $3\mid f$ & all\\
30 & $f\bmod12\notin\{4,8\}$ & all\\
31 & $3\mid f$ & $d_{31}$ or $d_3$ or $r\notin\{2,4\}$\\
\bottomrule\end{tabular}\end{center}
\textbf{Odd $q$, dimension 12.} Accept if $r=6$ or if $p=7$ with $f$ odd. Otherwise require at least one of $d_8,d_9$ and, in addition, either $r=1$ or $f=1$ with $r\in\{2,3,4,5\}$.

\textbf{Odd $q$, dimension 17.} If $17\nmid(q+1)$, require
\[
 q\bmod42\in\{3,5,13,17,19,27,31,33,41\}.
\]
If $17\mid(q+1)$, require $r\notin\{2,4\}$ or $2f=o_{17}(p)$.

\textbf{Odd $q$, dimension 18.} For $p=3$ require $f$ odd. For $p=7$ require $f=1$. For other primes accept if any of the following holds:
\[
 a\in\{2,5,8,10,11,13,17,19,20\},\quad
 (f=1,\ p\bmod84=43),\quad
 (f=3,\ p\bmod84\in\{67,79\}).
\]
\textbf{Example.} For $n=19$ or $23$, the table gives a positive answer for $\mathrm{PSU}_n(8)$ and a negative answer for $\mathrm{PSU}_n(64)$, since the exponents of 2 are 3 and 6, respectively.
\newpage
\section*{Symplectic and orthogonal groups}
Within each family and field parity every admissible dimension omitted from its table is affirmative. Use the natural dimension. Write $S$ for $r\in\{1,6\}$ and $T$ for $r\in\{0,1,6\}$.
\subsection*{Symplectic groups $\mathrm{PSp}_n(q)$, even $n\ge4$}
\begin{center}
\begin{tabular}{cll}
\toprule $n$ & Even $q$ & Odd $q$\\\midrule
4 & none & none\\
6 & none & $q\ge5$\\
8 & none & $p\ne7$\\
10 & none & $S$ and $p\ne3$\\
12 & none & $S$\\
16 & none & $p\ne3$\\
18 & $3\mid f$ & $T$\\
24 & $3\mid f$ & all\\\bottomrule
\end{tabular}\end{center}
The odd-field construction for $\mathrm{PSp}_6(q)$ with $q\ge5$ is due to Tamburini Bellani and Vsemirnov~\cite{TV6}. See also~\cite[Thm.~1.3(v)]{PT} for the complete row.
\subsection*{Odd-dimensional orthogonal groups $\mathrm P\Omega_n(q)$, odd $n\ge7$}
For even $q$ use $\mathrm{PSp}_{n-1}(q)$. For odd $q$ use the following table.
\begin{center}
\begin{tabular}{c|cccccc}
$n$ & 7&9&11&13&17&23\\\hline
Condition & none & $S$ & $S$ and $p\ne3$ & $p\ne7$ & $T$ and $p\ne3$ & $p\ne3$ or $3\mid f$
\end{tabular}\end{center}
\subsection*{Even-dimensional orthogonal groups $\mathrm P\Omega_n^\pm(q)$, even $n\ge8$}
\begin{center}
\begin{tabular}{clll}
\toprule $n$ & Even $q$, both signs & Odd $q$, plus & Odd $q$, minus\\\midrule
8,14 & $f\ge2$ & $p\ne3$ & $p\ne3$\\
10 & none & none & none\\
12 & $3\mid f$ & all & $T$\\
16,18 & $3\mid f$ & $S$ & $S$\\
24 & $3\mid f$ & $T$ & $T$\\\bottomrule
\end{tabular}\end{center}
\textbf{Conventions.} Omit $\mathrm{PSL}_2(2),\mathrm{PSL}_2(3),\mathrm{PSU}_3(2),\mathrm{PSp}_4(2)$.
Use the $\mathrm{PSL}_2(q)$ row for dimension two in the unitary and symplectic families and for $\mathrm P\Omega_3(q)$. Use $\mathrm{PSp}_4(q)$ for $\mathrm P\Omega_5(q)$.
In dimension four the minus type gives $\mathrm{PSL}_2(q^2)$ and the plus type is not simple. In dimension six the plus and minus types give $\mathrm{PSL}_4(q)$ and $\mathrm{PSU}_4(q)$, respectively.

\newpage
\section*{Relation to earlier results}
\textbf{Known cases.} The low-dimensional criteria on the first page are included for completeness. Macbeath~\cite{M} treated dimension two. For earlier restrictions in small dimensions see Di Martino, Tamburini and Zalesskii~\cite[Thms.~2--4]{DTZ}. Pellegrini and Tamburini Bellani~\cite[Thm.~1.3]{PT} give the list for simple groups admitting an absolutely irreducible projective representation of degree at most seven.

\textbf{Uniformity in the field.} Lucchini and Tamburini~\cite{LT} established large-rank results for several classical families. For the linear family, Lucchini, Tamburini and Wilson~\cite{LTW} obtained a uniform result from dimension 287. Together with Vsemirnov's intermediate-rank results~\cite[Eq.~(1) and Thm.~1.3]{V}, these cover all dimensions from 252 on, as well as many smaller dimensions. For a survey see~\cite{TV}.

\textbf{What is announced here.} The tables combine earlier results with the remaining parameter cases to give a criterion for each simple quotient. The six thresholds on the first page summarize this classification. For example, the linear threshold is 32 even though some individual dimensions between 32 and 251 were already known. The negative examples establish sharpness once the uniform positive ranges are granted.

\textbf{Comparison with non-generation results.} The distinction between matrix groups and simple quotients matters when applying Vincent and Zalesski~\cite{VZ}. For $n=19,23$ and $q=2^f$ with $f\equiv3\pmod6$, we also assert generation with exact orders $2,3,7$ in $\mathrm{SU}_n(q)$ itself. This differs from the exclusions in~\cite[Table~2, p.~24]{VZ}. In particular, $q=8$ gives a discrepancy in each dimension. We make no general claim that the quotient criteria classify the covering groups.

\end{document}